\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs}
\usepackage[letterpaper,textwidth=5.95in,textheight=8.55in,centering,
            headheight=14pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{HTML}{163C46}
\definecolor{link}{HTML}{105B68}
\usepackage[colorlinks,linkcolor=link,citecolor=link,urlcolor=link,hyperfootnotes=false,
    pdftitle={Almost-prime solutions of uc + ve = 2\textasciicircum k via a uniform determinant sieve},
    pdfsubject={Uniform counts and almost-prime solutions of a determinant equation},
    pdfdisplaydoctitle=true,bookmarksnumbered=true]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\renewcommand{\subsectionmark}[1]{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\cM}{\mathcal M}
\newcommand{\cI}{\mathcal I}
\newcommand{\cV}{\mathcal V}
\newcommand{\eps}{\varepsilon}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\Gd}{\Gamma_0(D)}
\newcommand{\mat}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}
\newcommand{\smat}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\supp}{supp}
\allowdisplaybreaks[1]
\title{Almost-prime solutions of \(uc+ve=2^k\)\\via a uniform determinant sieve}
\author{}
\date{}

\begin{document}
\thispagestyle{plain}
\begin{center}
  \makeatletter
  {\LARGE\bfseries\boldmath\color{ink}\@title\par}
  \makeatother
\end{center}
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{\textbf{Provenance.} OpenAI's Astra developed the mathematical
arguments and drafted the manuscript. Google's Neon provided critical
feedback. Further AI reviews used OpenAI Codex. The human submitter
serves solely as depositor and contact and claims no mathematical credit.}
\endgroup
\begin{abstract}
For every sufficiently large \(X=2^k\) we obtain \(\gg X/(\log X)^4\)
solutions of \(uc+ve=X\) in odd integers between \(\sqrt X/2\) and
\(\sqrt X\), with squarefree product and at most eleven prime factors
per variable. We prove a dimension-four sieve for the more general
equation \(ruc+sve=X\).
The coprime odd coefficients \(r,s\) and the four scales may vary
with \(X\). With \(L\) the shortest scale, the sieve level is
\(X^{-\eps}\min\{X^{25/64}/(rs),L\}\). Dividing out prescribed
factors preserves our absolute error bound even when individual
counts admit no useful relative estimate. We recover the two width
factors of Grimmelt and Merikoski by a direct dyadic Hecke argument
and use Poisson summation and a coprime lattice count in the
complementary range.
Assuming Ramanujan at \(2\), we can replace \(25/64\) by \(1/2\)
and eleven by nine.
\end{abstract}

\section[Main results]{The counting problem and main results}\label{sec:results}

Let \(X=2^k\) for an integer \(k\ge2\), and let \(r,s\) be coprime positive odd
integers. We seek solutions of
\begin{equation}\label{eq:target}
     ruc+sve=X,\qquad u,v,c,e\in\N\ \text{odd},
\end{equation}
with few prime factors in each variable. A prime dividing both \(u\)
and \(c\) enters the sieve modulus once. Dividing it out of both
variables multiplies \(r\) by its square. The resulting count can
fall outside the range of a useful relative error.

Both width factors in the spectral estimate occur in the determinant
theorem of Grimmelt and Merikoski \cite[Theorem~10.1 and Remark~4]{GM}
up to a small power loss. Their later kernel theorem
\cite[Theorem~7.1]{GMkernel} also gives the bound for a fixed smooth
test using only the Hecke eigenvalues at powers of \(2\).
Section~\ref{sec:comparison} details both comparisons.

Our direct spectral proof uses two derivatives. We impose oddness by
row and column divisions. For arbitrary scales we combine the
spectral estimate with a complementary Poisson count. Neither term of the
resulting absolute error increases under simultaneous divisions.
This gives a uniform level for the four-variable sieve, including
the double intersections, and a lower bound with squarefree product.

Write \(D=rs\). Our positive real scales \(U,V,C,E\) satisfy
\[
  rUC=sVE=X,\qquad L=\min(U,V,C,E).
\]
Fix \(F\in C_c^\infty((0,\infty)^4)\), extended by zero to \(\R^4\).
A sum with a star runs over \eqref{eq:target}. Put
\begin{align}
 N_F &=\sum\nolimits^* F(u/U,v/V,c/C,e/E),\label{eq:count}\\
 \cI_F&=\int_{(0,\infty)^3}
 F\left(x,y,t,\frac{1-xt}{y}\right)\frac{dx\,dy\,dt}{y}.
 \label{eq:integral}
\end{align}
The integral is induced by \(xt+yw=1\), with the reciprocal
Jacobian for the eliminated coordinate \(w\). We use
\[
 K(D)=\prod_{\ell\mid D}\frac{\ell}{\ell+1},\qquad
 M_F=\frac{XK(D)}{6\zeta(2)D}\cI_F ,
\]
where \(\ell\) denotes a prime. Products over the empty set equal one.

Let \(\theta\) be an admissible exponent for the normalized Satake
parameters at \(2\) in Section~\ref{sec:spectrum}, and set
\(\lambda=1/2-\theta\). The unconditional choices are
\(\theta=7/64\) and \(\lambda=25/64\) by Kim and Sarnak
\cite[Appendix~2, Proposition~2, p.~176]{Kim}. For \(0<\eta<\lambda\) the range in which
we seek a power saving is
\begin{equation}\label{eq:range}
           D\le X^{\lambda-\eta},\qquad L\ge X^\eta.
\end{equation}

\begin{theorem}[Smooth count]\label{thm:count}
For every \(\kappa>0\), uniformly in the coefficients and scales
with \(L\ge1\),
\begin{equation}\label{eq:asymp}
 |N_F-M_F|\ll_{F,\kappa}
   X^\kappa\left(X^{1-\lambda}+\frac{X}{DL}\right).
\end{equation}
In \eqref{eq:range} this gives \(N_F=M_F+O_{F,\kappa}(X^{1-\eta+\kappa}/D)\)
for any \(0<\kappa<\eta\).
\end{theorem}

\paragraph{The sieve level.}
Let \(A_d\) restrict \(N_F\) to \(d\mid uvce\), let \(g\) be the
local density in \eqref{eq:local}, and let \(\omega(d)\) count
distinct prime factors. In \eqref{eq:range}, Proposition~\ref{prop:level}
gives, for \(0<\kappa<\eps<\eta\),
\[
 Y=X^{-\eps}\min\{X^\lambda/D,L\},\qquad
 \sum_{\substack{d\le Y\\d\ \mathrm{odd,\ squarefree}}}
      4^{\omega(d)}|A_d-M_Fg(d)|
 \ll_{F,\kappa}\frac{X^{1-\eps+\kappa}}D .
\]
The spectral error in \eqref{eq:asymp} is independent of \(D\)
and gives the constraint \(X^\lambda/D\). The cutoff \(L\) keeps
the divided scales at least one. Dividing out the prescribed
factors cannot decrease \(DL\), so the lattice bound also holds
for every assignment.

Write \(P^-(n)\) for the least prime factor of \(n>1\), with
\(P^-(1)=\infty\), and \(\Omega(n)\) for its number of prime factors
with multiplicity. Let \(N_F(z)\) denote \eqref{eq:count} restricted
to \(P^-(uvce)>z\).

\begin{theorem}[Positive sieve]\label{thm:sieve}
Assume \(F\ge0\) and \(\cI_F>0\). Fix \(\rho,\delta>0\) such that
\begin{equation}\label{eq:siftcondition}
 \rho\beta_4+\delta\le
     \min\{\lambda-\log_X D,\ \log_X L\},
 \qquad \beta_4=9.0722\ldots ,
\end{equation}
where \(\beta_4\) is the dimension-four sifting limit of Diamond,
Halberstam and Richert \cite[p.~345]{DHR}, as reproduced in
\cite[Remark~2.49 and Table~1]{HK}. Then
\begin{equation}\label{eq:sieved}
 N_F(X^\rho)\asymp_{F,\rho,\delta}
     \frac{X}{D(\log X)^4}
           \prod_{\ell\mid D}\frac{\ell-1}{\ell-2}.
\end{equation}
\end{theorem}

The roughness condition concerns the four variables. The coefficients
may have small prime factors. There is no averaging over \(X,r,s\).

\begin{corollary}\label{cor:balanced}
For every sufficiently large \(X=2^k\) there are
\(\gg X/(\log X)^4\) positive odd solutions of \(uc+ve=X\) with all
four variables between \(\sqrt X/2\) and \(\sqrt X\), each having
at most eleven prime factors. Under Ramanujan at \(2\) the bound is
nine per variable.
\end{corollary}

\begin{proof}
Use scales \(\sqrt X\) and a nonnegative bump bounded by one, supported
in \((1/2,1)^4\) and positive at the point with all coordinates
\(1/\sqrt2\). In \eqref{eq:siftcondition} take \(\rho=0.043\)
unconditionally or \(0.055\) when \(\theta=0\). Since
\(\beta_4<9.0723\), both choices allow \(\delta=0.0005\).
The strict inequalities
\(12(0.043)>1/2\) and \(10(0.055)>1/2\) give the respective bounds.
\end{proof}

\begin{corollary}[Squarefree products]\label{cor:squarefree}
In Theorem~\ref{thm:sieve}, requiring \(uvce\) to be squarefree and
coprime to \(rs\) reduces \(N_F(X^\rho)\) by
\(O_{F,\rho}(X^{1-\rho}/D)\), so \eqref{eq:sieved} still holds. In particular,
both bounds in Corollary~\ref{cor:balanced} hold with \(u,v,c,e\)
squarefree and pairwise coprime.
\end{corollary}

We prove Corollary~\ref{cor:squarefree} in Section~\ref{sec:squarefree}.

\begin{remark}[Four prescribed divisors]
For positive odd \(a,b,p,q\) satisfying \(ap+bq=X\) with respective
scales \(A,B,X/A,X/B\), prescribe positive odd divisors
\(d_a,d_b,d_p,d_q\).
Divide them out and take
\[
  (r,s)=(d_a d_p,d_b d_q),\qquad
  (U,V,C,E)=\left(\frac{A}{d_a},\frac{B}{d_b},
                     \frac{X}{A d_p},\frac{X}{B d_q}\right).
\]
If \((r,s)>1\), an odd common prime would divide \(X\). Otherwise
\eqref{eq:asymp} applies as long as each remaining length is at least
one. For tuples satisfying \eqref{eq:range}, the absolute errors can
be added against coefficients bounded by \(O_\nu(D^\nu)\) for every
\(\nu>0\). Fix \(0<\kappa<\eta\). Apply Theorem~\ref{thm:count}
with \(\kappa/2\) and take \(\nu=\kappa/4\).
Since the sum of \(1/D\) costs \(O((1+\log X)^4)\), the aggregate
error is \(O_{F,\kappa}(X^{1-\eta+\kappa})\), with dependence also
on the coefficient bounds.
\end{remark}

\section[Hecke operators]{Hecke operators at odd level}\label{sec:spectrum}

Write \(G=\SL(\R)\), \(\Gamma=\SL(\Z)\), and
\(\Gd=\{\gamma\in\Gamma:D\mid\gamma_{21}\}\).
We use Haar measure \(dg=dx\,dy\,dz/|x|\) in the chart
\(g=\smat{x}{y}{z}{(1+yz)/x}\). This follows by eliminating the last
entry from Lebesgue measure at determinant one. In Iwasawa coordinates
\(g=\smat{1}{a}{0}{1}\diag(\sqrt b,1/\sqrt b)k_\phi\), with
\(k_\phi\) a rotation, the measure is \(da\,db\,d\phi/(2b^2)\).
The usual modular domain has area \(\pi/3\) and its generic rotation
fiber has length \(\pi\) since \(-I\in\Gamma\). Hence
\begin{equation}\label{eq:volume}
 \vol(\Gamma\backslash G)=\zeta(2),\qquad
 \cV_D:=\vol(\Gd\backslash G)=\zeta(2)D/K(D).
\end{equation}
Indeed, the cosets are counted by the lines in
\(\mathbb P^1(\Z/D\Z)\). At a prime power \(\ell^j\) there are
\(\ell^j+\ell^{j-1}\) such lines, by dividing the number of primitive
vectors by the number of units. The level-one index is one.

For \(n=2^j\), \(j\ge0\), put
\begin{equation}\label{eq:operator}
 H_n h(g)=\sum_{\substack{ad=n\\a,d>0}}\ \sum_{b\bmod d}
      h\left(n^{-1/2}\mat{a}{b}{0}{d}g\right),
 \qquad T_n=n^{-1/2}H_n .
\end{equation}
The constant eigenvalue of \(H_n\) is
\(\sigma_1(n)=\sum_{d\mid n}d=2n-1\).
Let \(\cM_n(D)\) consist of integral matrices of determinant \(n\)
with lower left entry divisible by \(D\). The triangular representatives
in \eqref{eq:operator} parametrize \(\Gd\backslash\cM_n(D)\).
Indeed, ordinary row reduction gives a unique representative modulo
\(\Gamma\) with \(0\le b<d\). The upper left entry of the original
matrix is a unit modulo \(D\), so the lower left entry of the reducing
matrix vanishes modulo \(D\). Right multiplication by \(\Gd\)
permutes these classes.

\begin{lemma}\label{lem:norm}
Assume that both normalized Satake parameters at \(2\) of every
weight-zero Maass newform of trivial character and odd level have
modulus at most \(2^\theta\), where \(0\le\theta<1/2\).
On the orthogonal complement of the constants in
\(L^2(\Gd\backslash G)\),
\begin{equation}\label{eq:norm}
         \norm{H_{2^j}}_{2\to2}\le (j+1)2^{j(1/2+\theta)} .
\end{equation}
\end{lemma}

\begin{proof}
Use the spectral decomposition on the group quotient and the
normalization of \cite[Proposition~3.1 and (3.5)--(3.6)]{GM}. The operators \(T_n\)
are self-adjoint at these indices for trivial character and commute
with the right action of \(G\). After diagonalization on multiplicity
spaces the Hecke eigenvalue is the same on all rotation types in a
copy of an irreducible representation. Since \(-I\) acts trivially,
the principal and complementary series occurring here contain a
weight-zero vector. In the cuspidal oldform decomposition
\cite[(5.1)]{BM}, lifts from a level dividing \(D\) retain the
eigenvalue at \(2\). Indeed, on a lift \(f(dz)\) with \(d\) odd,
multiplication by \(d\) permutes the translation residues modulo two.
For a holomorphic newform of weight \(m\) with first coefficient one,
the \(T_2\) eigenvalue is \(2^{-(m-1)/2}a_f(2)\). Deligne's theorem
\cite[Theorem~8.2]{Deligne} gives parameters of modulus one, and
complex conjugation gives the antiholomorphic case.

For the continuous spectrum use the Eisenstein newforms and their
lifts in Young \cite[Theorem~8.1 and (8.3)--(8.4)]{Young}. This
allows arbitrary odd \(D\) without assuming that each series attached
to a cusp is a Hecke eigenfunction. For almost every real spectral
parameter the two inducing characters at \(2\) are unramified and
unitary, so both normalized parameters have modulus one
\cite[(4.2) and (4.13)]{Young}. The residual constant has been removed.
Thus on almost every nonconstant constituent the roots
\(\alpha,\beta\) have \(\alpha\beta=1\) and moduli at most \(2^\theta\).
The recursion \(T_2T_{2^i}=T_{2^{i+1}}+T_{2^{i-1}}\) for \(i\ge1\)
gives the eigenvalue \(\sum_{a=0}^j\alpha^a\beta^{j-a}\) for
\(T_{2^j}\). The bound follows by taking the spectral supremum and
restoring the factor \(2^{j/2}\).
\end{proof}

In particular the sharp case \(\theta=0\) requires only the bound
\(2\sqrt2\) for the cuspidal eigenvalues of \(H_2\), since
\(\alpha+\beta\) is real. No estimate for exceptional Laplace
eigenvalues enters Lemma~\ref{lem:norm}.

\section[Two stabilizers]{Two stabilizers and the odd-entry restriction}\label{sec:width}

Write \(a(h)=\diag(h,h^{-1})\) for \(h>0\). For the moment let
\(0<\xi,\psi\le1\) be independent parameters, and set
\[
   B_1=a(\xi),\qquad B_2=a(\psi)^{-1},\qquad
   W=\left(1+\frac{\xi^{-2}}{D}\right)^{1/2}
     \left(1+\frac{\psi^{-2}}{r}\right)^{1/2}.
\]
Let \(\mathcal A_j(f)\) be the sum of
\(f(B_1^{-1}2^{-j/2}M B_2)\) over integral matrices
\[
   M=\mat{a}{-b}{q}{p},\qquad
   \det M=2^j,\quad r\mid p,\quad s\mid q ,
\]
without any parity restriction. Here \(f\in C_c^\infty(G)\).
Write \(\mathcal O_j(f)\) for the restriction to all four entries odd.

\begin{proposition}\label{prop:width}
Uniformly in the odd coprime coefficients and the two parameters,
\begin{align}
 \mathcal A_j(f)
   &=\frac{2^{j+1}-1}{\cV_D}\int_G f\,dg
      +O_f\big((1+j)2^{j(1/2+\theta)}W\big),\label{eq:all}\\
 \mathcal O_j(f)
   &=\frac{2^j}{6\cV_D}\int_G f\,dg
      +O_f\big((1+j)2^{j(1/2+\theta)}W\big)
       \qquad(j\ge2).\label{eq:odd}
\end{align}
The constants are uniform on families with common compact support
and bounded derivatives through order two.
\end{proposition}

For a fixed smooth \(f\), the unrestricted estimate \eqref{eq:all}
also follows from Grimmelt and Merikoski \cite[Theorem~7.1]{GMkernel},
as detailed in Section~\ref{sec:comparison}. The two-derivative
bound here concerns the spectral argument. The rapid decay in
Section~\ref{sec:long} uses higher derivatives of the fixed weight \(F\).

\subsection{Moving the two congruences to one level}

Choose \(\gamma_0\in\Gamma\) congruent to
\(\smat{0}{-1}{1}{0}\) modulo \(r\) and to \(I\) modulo \(s\).
One explicit choice is
\(\smat{1}{-h}{0}{1}\smat{1}{0}{h}{1}\smat{1}{-h}{0}{1}\)
with \(h\equiv1\bmod r\), \(h\equiv0\bmod s\).
The entry \((M\gamma_0)_{21}\) is congruent to \(p\) modulo \(r\)
and to \(q\) modulo \(s\). Thus \(M\mapsto M\gamma_0\) is a bijection
onto \(\cM_{2^j}(D)\) before the parity condition.

For prime determinant at level one, Sarnak
\cite[(3.7)--(3.11), pp.~467--468]{Sarnak} applies a Hecke operator
to a periodized test and evaluates at the identity. Here the congruences
and the right scaling move the evaluation point to
\(g_0=\gamma_0^{-1}B_2\). Put
\begin{equation}\label{eq:period}
   P(g)=\sum_{\gamma\in\Gd}f(B_1^{-1}\gamma g),
   \qquad \mathcal A_j(f)=(H_{2^j}P)(g_0).
\end{equation}
Unfolding gives \(\overline P=\cV_D^{-1}\int_G f\,dg\) for the mean
of \(P\). We estimate the remaining contribution at \(g_0\) without
any dependence on the size of the lift \(\gamma_0\).

\subsection{The two local multiplicities}

For the passage from a Hecke norm bound to a pointwise estimate
on a fixed quotient, see Str\"ombergsson and Venkatesh
\cite[Lemma~2 and proof of Lemma~5, (14)]{SV}.
Here we track the cost at each of two moving points as the level varies.

Use the order-two Sobolev norm given by a fixed basis of the Lie algebra
acting through right translations, summed over derivatives of orders
zero, one and two. If two translates in \eqref{eq:period} meet at a
point then their ratio \(\gamma\in\Gd\) satisfies
\(B_1^{-1}\gamma B_1\in(\supp f)(\supp f)^{-1}\).
Its diagonal entries are bounded. The upper right entry is
\(O_f(\xi^2)\). The lower left is \(O_f(\xi^{-2})\) and divisible
by \(D\). Fixing one translate, the number of possibilities for
the other is \(O_f(1+\xi^{-2}/D)\). The derivatives fall on \(f\)
with the same support. Cauchy--Schwarz at each point followed by
unfolding the squared terms yields
\begin{equation}\label{eq:sob}
  \norm{P-\overline P}_{H^2}
          \ll_f (1+\xi^{-2}/D)^{1/2}.
\end{equation}

For evaluation at \(g_0\), take a fixed relatively compact identity
neighborhood \(B\) and use the local Sobolev embedding
\(H^2\hookrightarrow C^0\) in dimension three on \(g_0B\).
The number of lifts of a point in this neighborhood is bounded by
the number of matrices \(\gamma\in\gamma_0\Gd\gamma_0^{-1}\)
for which \(B_2^{-1}\gamma B_2\in BB^{-1}\).
This conjugate group stabilizes the second coordinate line modulo
\(r\) and the first modulo \(s\). In particular the upper right
entry is divisible by \(r\). It is \(O(\psi^{-2})\), while the lower left
is \(O(\psi^2)\) and the diagonal entries are bounded. Consequently,
for smooth \(h\) of finite Sobolev norm,
\begin{equation}\label{eq:eval}
      |h(g_0)|\ll (1+\psi^{-2}/r)^{1/2}\norm h_{H^2}.
\end{equation}
Indeed the local integral of each squared derivative is bounded by
the corresponding global integral times the multiplicity.

The Hecke operator commutes with these derivatives. The positive-order
derivatives of \(P\) have mean zero by right invariance of Haar measure.
Applying Lemma~\ref{lem:norm} to \(P-\overline P\) and its derivatives,
then using \eqref{eq:sob} and \eqref{eq:eval}, proves \eqref{eq:all}.
The two factors in \(W\) arise from different congruences.

\subsection{Removing the even entries}

We keep the level odd throughout. For \(i,h\in\{1,2\}\) let \(D_i\)
double coordinate \(i\) and fix the other. Write \(d_i=2^{-1/2}D_i\).
For a test \(f\) set
\[
 f_{i*}(g)=f(d_i g),\quad f_{*h}(g)=f(g d_h),\quad
 f_{ih}(g)=f(d_i g d_h).
\]
These tests restore a divided row, column, or both after determinant
normalization, since the diagonal factors commute with \(B_1,B_2\).
All have the same Haar integral as \(f\). The odd divisibility
conditions are unchanged by the divisions.

Let \(\mathcal C_j^{ih}(f)\) count the terms in \(\mathcal A_j(f)\)
for which entry \((i,h)\) is odd. Write \(i'=3-i,\ h'=3-h\).
For \(j\ge2\), an even entry at \((i,h)\) forces row \(i\) or
column \(h\) to be even, by reduction of the determinant modulo two.
In their intersection only the opposite entry \(M_{i'h'}\) can be odd.
The two disjoint cases give the following counts at determinant \(2^{j-2}\).
\begin{center}
\begin{tabular}{@{}lll@{}}
 \toprule
 Opposite entry & Division & Contribution\\
 \midrule
 Even & Divide every entry by \(2\) & \(\mathcal A_{j-2}(f)\)\\
 Odd  & Halve row \(i\) and column \(h\) & \(\mathcal C_{j-2}^{i'h'}(f_{ih})\)\\
 \bottomrule
\end{tabular}
\end{center}
In the first case scalar restoration disappears on normalization.
In the second, \(4\mid M_{ih}M_{i'h'}\) since the other diagonal
product and the determinant are multiples of four. Thus \(4\mid M_{ih}\),
as required to halve this entry twice. The opposite corner stays
odd. Both divisions are reversible. Inclusion-exclusion now gives
\begin{align}
 \mathcal C_j^{ih}(f)
  ={}&\mathcal A_j(f)-\mathcal A_{j-1}(f_{i*})
         -\mathcal A_{j-1}(f_{*h}) \notag\\
    &+\mathcal A_{j-2}(f)+
        \mathcal C_{j-2}^{i'h'}(f_{ih}).\label{eq:corner}
\end{align}
In units of \(\cV_D^{-1}\int f\), the four unrestricted
terms contribute
\[
 (2^{j+1}-1)-2(2^j-1)+(2^{j-1}-1)=2^{j-1}.
\]
The main coefficient \((2/3)2^j\) solves this recurrence with step two.
For \(j=0,1\) a smooth compact majorant of \(|f|\) and \eqref{eq:all}
bound the discrepancy by \(O_f(W)\). Two recursive steps return to
the original corner and the original test, since
\[
 (f_{ih})_{i'h'}(g)=f(d_i d_{i'}\,g\,d_{h'}d_h)=f(g)
 \qquad (d_1d_2=I).
\]
Thus only \(f,f_{ih}\) and their one-step translates occur.
The errors at depth \(a\) are bounded by a constant times
\((1+j)2^{(j-2a)(1/2+\theta)}W\). Summing the geometric series gives
\begin{equation}\label{eq:oneodd}
 \mathcal C_j^{ih}(f)=\frac{2\cdot2^j}{3\cV_D}\int_G f\,dg
     +O_f\big((1+j)2^{j(1/2+\theta)}W\big).
\end{equation}

Finally remove all-even matrices. The remaining matrices have rank
one modulo two, so at most one row and at most one column vanish
there. All entries are odd precisely when neither event occurs.
Inclusion-exclusion gives
\begin{align}
 \mathcal O_j(f)={}&\mathcal A_j(f)
   -\sum_i\mathcal A_{j-1}(f_{i*})
   -\sum_h\mathcal A_{j-1}(f_{*h})\notag\\
  &+3\mathcal A_{j-2}(f)
   +\sum_{i,h}\mathcal C_{j-2}^{i'h'}(f_{ih}).\label{eq:allodd}
\end{align}
The coefficient \(3=-1+2+2\) belongs entirely to the all-even
matrices. We remove them once from \(\mathcal A_j\) and add them
back once in each of the two row and two column subtractions.
Every remaining intersection has odd opposite corner, as in the table.
By \eqref{eq:all} and \eqref{eq:oneodd} the main coefficient is
\[
 (2^{j+1}-1)-4(2^j-1)+3(2^{j-1}-1)
            +4\cdot\tfrac23\,2^{j-2}=\tfrac16\,2^j .
\]
This proves \eqref{eq:odd} and completes Proposition~\ref{prop:width}.

\section[The cofactor count]{Sorting the lengths and applying Poisson summation}
\label{sec:poisson}

We now prove Theorem~\ref{thm:count}. Interchange the variables
within each product so that \(U\le C\) and \(V\le E\), and then
exchange the two products if necessary so that \(U\le V\).
Permute \(F\) accordingly. These changes preserve \(\cI_F\) by
\eqref{eq:integral}, or by integrating against the constraint
\(xt+yw=1\). Now \(U\le V\le\sqrt X\). Define
\begin{equation}\label{eq:R}
     R=\frac{CE}{X}=\frac{X}{D U V}.
\end{equation}
The product \(CE\) is the largest product of lengths taken from
different summands of \eqref{eq:target}.

\subsection{The range of the Hecke estimate}

Realize the solutions as matrices with \(a=u,\ b=v,\ p=rc,\ q=se\).
Use
\[
     \xi=\sqrt{UV/X},\qquad \psi=\sqrt{U/V}.
\]
Both are at most one, and
\[
  B_1^{-1}\frac{M}{\sqrt X} B_2
      =\mat{u/U}{-v/V}{e/E}{c/C}.
\]
Thus \(f(\smat{x}{-y}{w}{t})=F(x,y,t,w)\) on \(G\) gives
\(\mathcal O_k(f)=N_F\). Using the upper right entry as the pivot
in the Haar measure gives \(dg=dx\,dy\,dt/y\) in this chart, so
\(\int_G f\,dg=\cI_F\). The two terms controlling multiplicities
satisfy
\begin{equation}\label{eq:widths}
  \frac{\xi^{-2}}{D}=R,\qquad
  \frac{\psi^{-2}}{r}=\frac{V}{Ur}=\frac{VC}{X}\le R .
\end{equation}
For \(R\le X^{\kappa/2}\), \(W\le 1+R\), so Proposition~\ref{prop:width}
gives an error
\[
  \ll_F (1+k) X^{1/2+\theta+\kappa/2}
    \ll_{F,\kappa} X^{1-\lambda+\kappa}.
\]
This gives the first term of \eqref{eq:asymp} for every odd level \(D\).

\subsection{The long progression}\label{sec:long}

Suppose \(R>X^{\kappa/2}\). Fix positive odd \(u,v\). An integral
solution exists only if \((ru,sv)=1\), since this gcd is odd and
divides \(2^k\). Conversely under this coprimality condition, \(c\)
runs through one residue class modulo \(sv\). Restricting \(c\)
to be odd gives one class modulo \(2sv\), and \(e\) is then
automatically odd. Positivity is enforced by \(F\).

For \(x,y>0\) put
\[
 f_{x,y}(t)=F\left(x,y,t,\frac{1-xt}{y}\right),
 \qquad W_F(x,y)=\frac1y\int_{\R} f_{x,y}(t)\,dt.
\]
With \(x=u/U\), \(y=v/V\), the inner weight is \(f_{x,y}(c/C)\).
On its support \(C/(2sv)=R/(2y)\asymp_F R\). Writing \(c_0\)
for the residue and using the Fourier kernel \(e^{-2\pi i t\tau}\),
Poisson summation gives
\[
 \sum_{c\equiv c_0\bmod 2sv} f_{x,y}(c/C)
  =\frac C{2sv}\sum_{h\in\Z}
       e^{2\pi i h c_0/(2sv)}
       \widehat f_{x,y}\left(\frac{hC}{2sv}\right).
\]
For every \(a>1\) the nonzero frequencies contribute
\(O_{F,a}(R^{1-a})\) per pair, by smoothness on a fixed compact set.
There are \(O_F(UV)\) pairs since \(U,V\ge1\). The total is
\(O_{F,a}((X/D)R^{-a})\) since \(UVR=X/D\). For any fixed \(J>0\)
choose \(a>\max\{1,2(J+1)/\kappa\}\) to obtain
\begin{equation}\label{eq:zero}
 N_F=\frac X{2D}\frac1{UV}
     \sum_{\substack{u,v>0\ \mathrm{odd}\\(ru,sv)=1}}
           W_F(u/U,v/V)+O_{F,\kappa,J}(X^{-J}).
\end{equation}
The reciprocal of the first width ratio in \eqref{eq:widths} is
therefore the scale of the dual sum up to bounded factors. Fixing
\(u,e\) and summing in \(v\) instead gives spacing \(2ru\)
and dual scale \(X/(VC)\), the reciprocal of the second ratio.

Duke, Friedlander and Iwaniec \cite[Theorem~1, (5)]{DFIdet} give
a related integral main term for a difference of products in separate
dyadic ranges with two smooth weights and two coefficient sequences.
Bettin and Chandee \cite[Corollary~1, (1.4)]{BC} improve the error
term. In both main terms the indices \(n_1,n_2\) of the coefficient
sequences satisfy \(\gcd(n_1,n_2)\mid\Delta\), where \(\Delta\)
is the determinant.
Here \((ru,sv)\mid 2^k\) forces \((ru,sv)=1\) by oddness.
Restricting \(c\) to odd integers accounts for
the factor \(1/2\) in \eqref{eq:zero}.

\subsection{The coprimality factor}

The conditions on \(u,v\) in \eqref{eq:zero} are
\((u,2s)=(v,2r)=(u,v)=1\). Expand the last condition by
M\"obius inversion. A common divisor \(g\) must satisfy \((g,2D)=1\)
and \(g\ll_F T:=\min(U,V)\). For each such \(g\) remove it from
both variables and impose the other two restrictions by
inclusion-exclusion. On a rectangular sublattice of steps \(ga,gb\)
the smooth sum equals
\[
 \frac{UV}{g^2ab}\int W_F+
       O_F\left(1+\frac{U}{ga}+\frac{V}{gb}\right).
\]
This follows by bounded variation in each variable. Since \(L\ge1\),
\(rUC=sVE=X\) implies \(r,s\le X\), so \(\tau(2s)\tau(2r)=X^{o(1)}\)
uniformly. Summing over \(a\mid2s,\ b\mid2r\) and \(g\), then dividing
by \(UV\), bounds the total error for every \(\nu>0\) by
\[
 \ll_F \tau(2s)\tau(2r)\left(\frac{T}{UV}
      +\left(\frac1U+\frac1V\right)\log(2T)\right)
 \ll_{F,\nu} X^\nu/T .
\]
Extending the main series to infinity costs \(O_F(1/T)\). Its coefficient is
\begin{equation}\label{eq:coprime}
 \frac{\varphi(2s)}{2s}\frac{\varphi(2r)}{2r}
   \prod_{\ell\nmid 2D}(1-\ell^{-2})
     =\frac{K(D)}{3\zeta(2)}.
\end{equation}
Now \(T=U=L\) and \(\int W_F=\cI_F\). Taking \(\nu=\kappa/2\)
gives a lattice error \(O_{F,\kappa}(X^{1+\kappa/2}/(DL))\).
Since \(R>1\) implies \(DL\le DUV<X\), this also absorbs the
error in \eqref{eq:zero} with \(J=1\). This proves \eqref{eq:asymp}.
Under \eqref{eq:range} each term in parentheses there is at most
\(X^{1-\eta}/D\). \hfill\(\square\)

\begin{remark}
A lower bound on the cofactor lengths has a concrete role. Take
\(U=1,\ r\asymp X^{1/4}\) odd, \(s=1,\ V=X^{1/3}\), and determine
\(C,E\) by the scale relations. A nonnegative bump supported in
\(1.2<x<1.4\) can have \(\cI_F>0\), although no integer \(u\)
lies in the window. The discrete sum in \eqref{eq:zero} vanishes.
Replacing it by its integral would give a spurious main term.
\end{remark}

\section[The sieve level]{Local densities and the level of distribution}
\label{sec:level}

Recall that \(A_d\) is the contribution to \(N_F\) of \(d\mid uvce\).
We estimate it for odd squarefree \(d\). Positivity of the weight
will enter only in Section~\ref{sec:applications}.

\subsection{Single and double intersections}

Schindler and Sofos \cite[\S4.3, pp.~25--26, (4.7)]{SS} adapt the
proof of Br\"udern and Fouvry \cite[Lemma~8]{BF} to express product
divisibility in terms of coordinate divisibilities. They obtain a
multiplicative density and sum the absolute errors. In our setting
the determinant restricts the possible intersections.

An odd prime \(\ell\) cannot divide both \(uc\) and \(ve\). Inclusion-exclusion
for \(\ell\mid uvce\) gives four single terms and two possible pairs,
\(\ell\mid(u,c)\) and \(\ell\mid(v,e)\). If \(\ell\mid r\), both \(v,e\)
are units modulo \(\ell\), leaving the two singles on \(u,c\) and
their intersection. The case \(\ell\mid s\) is symmetric.

Dividing each selected variable and its scale by the same divisor
leaves every argument of \(F\) unchanged. All assignments therefore
use the same \(\cI_F\) and implied constant in \eqref{eq:asymp}.
On the first side a single replaces \(r\) by \(r\ell\), a pair by
\(r\ell^2\), and similarly for \(s\) on the second side.
The factors multiplying \(M_F\) in the resulting main terms are
\[
\begin{array}{c@{\qquad}cc}
 \toprule
  &\text{one allowed variable}&\text{one allowed pair}\\
 \midrule
 \ell\nmid D&1/(\ell+1)&1/(\ell(\ell+1))\\
 \ell\mid D&1/\ell&1/\ell^2\\
 \bottomrule
\end{array}
\]
by the formula for \(K\). The local factors multiply at distinct primes.
Define \(g\) multiplicatively on squarefree integers by \(g(2)=0\)
and, for odd primes,
\begin{equation}\label{eq:local}
 g(\ell)=
  \begin{cases}
    (4\ell-2)/(\ell(\ell+1)),&\ell\nmid D,\\
    2/\ell-1/\ell^2,&\ell\mid D .
  \end{cases}
\end{equation}
Thus \(0\le g(\ell)<1\) even at \(3\), and the signed main terms sum to \(M_Fg(d)\).

\subsection{Summing the absolute errors}

\begin{proposition}[Level for the four cofactors]\label{prop:level}
For every \(\kappa>0\) and \(1\le Y\le L\),
\begin{equation}\label{eq:general-remainder}
 \mathcal E(Y):=\sum_{\substack{d\le Y\\d\ \mathrm{odd,\ squarefree}}}
       4^{\omega(d)}|A_d-M_Fg(d)|
 \ll_{F,\kappa} X^\kappa Y
      \left(X^{1-\lambda}+\frac{X}{DL}\right).
\end{equation}
In particular, under \eqref{eq:range} with \(0<\kappa<\eps<\eta\),
\begin{equation}\label{eq:remainder}
 Y=X^{-\eps}\min\{X^\lambda/D,L\}
 \quad\Longrightarrow\quad
 \mathcal E(Y)\ll_{F,\kappa} X^{1-\eps+\kappa}/D .
\end{equation}
\end{proposition}

\begin{proof}
For odd squarefree \(d\le L\), expand \(d\mid uvce\) as above.
In each allowed term let \(t\mid d\) be the product of primes assigned
to a pair. The four divisors removed have least common multiple \(d\)
and product \(dt\). The new coefficients are coprime, and their
product \(D'\) and the shortest remaining length \(L'\) satisfy
\[
     D'=Ddt,\qquad L'\ge L/d\ge1,\qquad D'L'\ge DtL.
\]
Thus \(X/(D'L')\le X/(DtL)\) in \eqref{eq:asymp}, while the spectral
term is unchanged even for \(D'>X^\lambda\). Applying Theorem~\ref{thm:count}
with \(\kappa/2\) and summing over at most \(6^{\omega(d)}\) assignments gives
\begin{equation}\label{eq:pointwise}
 |A_d-M_Fg(d)|\ll_{F,\kappa}
  6^{\omega(d)}X^{\kappa/2}
       \left(X^{1-\lambda}+\frac{X}{DL}\right)
 \qquad(d\le L).
\end{equation}
For any \(1\le Y\le L\), the sieve weight changes \(6\) to \(24\).
By an Euler product and Mertens' theorem,
\begin{equation}\label{eq:weights}
 \sum_{\substack{d\le Y\\d\ \mathrm{squarefree}}}24^{\omega(d)}
 \le Y\prod_{\ell\le Y}(1+24/\ell)
 \ll Y(1+\log Y)^{24}\ll_\kappa YX^{\kappa/2},
\end{equation}
since \(L\le\sqrt X\). Combining \eqref{eq:pointwise} and
\eqref{eq:weights} proves \eqref{eq:general-remainder}. For the stated
choice of \(Y\), both \(YX^{1-\lambda}\) and \(YX/(DL)\) are at
most \(X^{1-\eps}/D\), proving \eqref{eq:remainder}.
\end{proof}

Requiring an asymptotic for every term would restrict \(Ddt\), which
can be as large as \(Dd^2\). The absolute bound \eqref{eq:general-remainder}
retains the level supplied by \eqref{eq:asymp}.

\section[Positive lower bounds]{The lower bound and explicit examples}
\label{sec:applications}

\subsection{Proof of Theorem~\ref{thm:sieve}}

For odd primes the first density in \eqref{eq:local} dominates the
second and equals \(4/\ell+O(\ell^{-2})\). Mertens' theorem therefore
gives, uniformly in \(D\), the dimension-four upper product condition
\[
 \prod_{w\le\ell<z}(1-g(\ell))^{-1}
 \le\left(\frac{\log z}{\log w}\right)^4
        \left(1+\frac{C_0}{\log w}\right)
   \qquad (2\le w<z)
\]
for an absolute \(C_0\). In \cite[Definition~1.3, (1.5)]{DH} take the
odd primes and local weights \(\ell g(\ell)\).
Write \(\Pi_D(z)=\prod_{\ell\le z}(1-g(\ell))\).

We recall the form of the Diamond--Halberstam--Richert sieve we use.
Give each integer \(n\) the sum of the weights of all tuples with
\(uvce=n\). For this nonnegative sequence take main mass \(M_F\),
local masses \(M_Fg(d)\) and level \(Y\). Set
\(z'= \lfloor z\rfloor+1/2\), \(b=\log Y/\log z'\), and
\(\mathcal E=\mathcal E(Y)\) as in Proposition~\ref{prop:level}.
In the range where \(b\) stays in a compact subinterval of
\((1,\infty)\), the sieve gives
\begin{align*}
 N_F(z)&\ge M_F \Pi_D(z)\big(f_4(b)-o(1)\big)-2\mathcal E,\\
 N_F(z)&\le M_F \Pi_D(z)\big(F_4(b)+o(1)\big)+2\mathcal E .
\end{align*}
Here \(f_4,F_4\) are the lower and upper sieve functions. The errors
inside the parentheses are \(O((\log\log Y)^2/(\log Y)^{1/10})\)
by Diamond and Halberstam \cite[Theorem~9.1]{DH}. For the inequalities
in this form and the defining equations for the sieve functions,
see the restatement in Franze and Kao \cite[(19)--(22)]{FK}. The fixed
dimension and absolute \(C_0\) give uniformity in the coefficients
and scales. To pass from multisets to real weights \(w\ge0\), take
\(\lfloor Tw\rfloor\) copies of each tuple and main mass \(TM_F\),
divide the inequalities by \(T\), and let \(T\to\infty\) at fixed
\(X\). All sums are finite. The lower function is positive for
\(b>\beta_4\) by \cite[Theorem~6.1]{DH}. The interval computation of Booker and Browning
\cite[\S5.2.6 and second ancillary table, \(\kappa=4\)]{BB} gives
\(9.07224<\beta_4<9.07225\). Using \(z'\) gives
the strict cutoff \(P^-(uvce)>z\).

Since \(D\ge1\), \eqref{eq:siftcondition} forces \(0<\delta<\lambda\)
and gives \(D\le X^{\lambda-\delta}\), \(L\ge X^\delta\).
Thus \eqref{eq:range} holds with \(\eta=\delta/2\). Take
\(\eps=\delta/4\), \(\kappa=\delta/8\) in \eqref{eq:remainder}
and set \(z=X^\rho\). Then \(Y\ge X^{\rho\beta_4+3\delta/4}\), so
\[
   \beta_4+\frac{3\delta}{4\rho}+o(1)\le b
      \le\frac{\lambda}{\rho}+o(1).
\]
The sieve functions are thus bounded above and bounded away from
zero. To evaluate the main scale, first use the density for
\(\ell\nmid D\) at every odd prime. Its product has order
\((\log z)^{-4}\). For each \(\ell\mid D\) up to \(z\), combining
the change in density with the factor in \(K(D)\) gives exactly
\begin{equation}\label{eq:correction}
 \frac{\ell}{\ell+1}\,
   \frac{(1-1/\ell)^2}{1-(4\ell-2)/(\ell(\ell+1))}
       =\frac{\ell-1}{\ell-2}.
\end{equation}
There are \(O_\rho(1)\) prime divisors of \(D\) larger than \(z\).
For each such prime the ratio of its actual factor to the correction
in \eqref{eq:correction} is \(1+O(1/z)\). Consequently
\[
  M_F \Pi_D(z)\asymp_{F,\rho}
    \frac{X}{D(\log X)^4}\prod_{\ell\mid D}\frac{\ell-1}{\ell-2}.
\]
By \eqref{eq:remainder}, \(\mathcal E\ll_{F,\delta}X^{1-\delta/8}/D\),
which proves \eqref{eq:sieved}. \hfill\(\square\)

\subsection{An unbalanced box with a prescribed prime}\label{sec:prescribed}

Fix \(0<c_1<c_2\) and let \(m\) be any prime in
\([c_1X^{6/16},c_2X^{6/16}]\). Consider
\[
  muc+ve=X,\qquad
  U=X^{5/16},\quad V=X^{7/16},\quad
  C=X/(mU),\quad E=X/V .
\]
Here \(D=m\), and \(X/D\asymp X^{40/64}\). With the variables
kept in this order, \(\xi^{-2}=X^{1/4}\) and
\(\psi^{-2}=X^{1/8}\). Dividing either quantity by \(m\) makes it
bounded. The table compares the exponents of \(X\) in the error of
\eqref{eq:odd} at \(\theta=7/64\), ignoring \(1+k\).

\begin{center}
\begin{tabular}{@{}lcc@{}}
 \toprule
 Congruence information used & Bound for \(W\) & Error exponent\\
 \midrule
 Neither stabilizer & \(O(X^{12/64})\) & \(51/64\)\\
 Periodization only & \(O(X^{4/64})\) & \(43/64\)\\
 Evaluation only & \(O(X^{8/64})\) & \(47/64\)\\
 Both stabilizers & \(O(1)\) & \(39/64\)\\
 \bottomrule
\end{tabular}
\end{center}

Only the last line gives an error below the main scale. The largest
product of lengths from opposite summands is \(\asymp X^{14/16}\),
so the long progression argument also gives no saving here by
absolute estimation of nonzero frequencies.

Take \(F\) as in the proof of Corollary~\ref{cor:balanced}. The
limiting exponent in \eqref{eq:remainder} is \(25/64-6/16=1/64\).
Since \(1/64-9.07225/581>10^{-5}\), we can take
\(\rho=1/581\) and \(\delta=5\cdot10^{-6}\) in
\eqref{eq:siftcondition} for all sufficiently large \(X\) depending
on \(c_1,c_2\). Theorem~\ref{thm:sieve} gives
\(\gg X^{5/8}/(\log X)^4\) solutions with \(P^-(uvce)>X^{1/581}\)
for each such \(m\). The corresponding bounds for
\(\Omega(u),\Omega(v),\Omega(c),\Omega(e)\) are \(181\), \(254\), \(181\) and \(326\),
respectively. Their size illustrates how little sieve level remains
near the coefficient threshold. The result here is uniformity in a
prescribed prime. We have made no attempt to optimize these integers.

\subsection{Removing repeated primes}\label{sec:squarefree}

\begin{proof}[Proof of Corollary~\ref{cor:squarefree}]
Put \(z=X^\rho\) and restrict to \(P^-(uvce)>z\). Since \(uc,ve<X\),
each pair of products has at most
\(\tau(uc)\tau(ve)\le 2^{\Omega(uvce)}\le 2^{2/\rho}\) factorizations.
The odd summands \(ruc,sve\) are coprime since their sum is a power
of two. Hence a prime square dividing \(uvce\) divides \(uc\) or \(ve\).

Suppose \(p^2\mid uc\). Write \(uc=p^2 n,\ ve=m\), so that
\[
              rp^2n+sm=X,\qquad z<p\le\sqrt{X/r}.
\]
If there is a solution then \((rp^2,s)=1\). Thus \(n<X/(rp^2)\)
lies in one class modulo \(s\) and determines \(m\), giving at most
\(1+X/(Dp^2)\) pairs. Summing over both sides and using
\(\sum_{p>z}p^{-2}\ll 1/z\), the total weight lost is
\[
   \ll_{F,\rho} \sqrt{X/r}+\sqrt{X/s}+\frac{X}{Dz}
   \ll \frac{X^{1-\rho}}{D}.
\]
Indeed \eqref{eq:siftcondition} gives \(D\le X^{1/2-\rho}\).
For \(r=s=1\) one can simply count \(n<X/p^2\), since \(m\)
is then determined.

It remains to exclude primes \(p\mid D\) that divide \(uvce\).
Each such prime exceeds \(z\). If \(p\mid r\), then \(p\nmid ve\),
so \(p\mid uc\). Replacing \(p^2\) by \(p\) above gives at most
\(1+X/(Dp)\) pairs. The case \(p\mid s\) is symmetric. There are
\(O_\rho(1)\) prime divisors of \(D\) above \(z\), giving the same
bound for this loss. The two losses together are
\(o(X/(D(\log X)^4))\), negligible in \eqref{eq:sieved}.
Finally, squarefreeness of the product is equivalent to squarefreeness
of all four factors and pairwise coprimality.
\end{proof}

In the box of Section~\ref{sec:prescribed} we can therefore require \(muvce\)
to be squarefree.

\section[Comparison]{Comparison with earlier counts and sieves}\label{sec:comparison}

Grouping \(uc\) and \(ve\) in \eqref{eq:target} gives a quadratic
divisor problem. Duke, Friedlander and Iwaniec \cite[(1) and Theorem~1]{DFI}
study two full divisor functions on a linear constraint with variable
coefficients. For separate windows see the determinant counts
discussed in Section~\ref{sec:long}.

For the determinant \(ad-bc=h\), Ganguly and Guria
\cite[Theorem~1.1]{GG} use a common smooth weight on
four positive entries. At \(h=X\) and scale \(\sqrt X\), their error
is \(O_\nu(X^{1/2+7/64+\nu})\), matching the unconditional spectral
exponent in \eqref{eq:asymp}. They also note that their method treats
\(\alpha ad-\beta bc=h\) for integers \(\alpha,\beta\) with
\(\alpha\beta>0\) and \(\gcd(\alpha,\beta)\mid h\)
\cite[Remark~1.4]{GG}. The remark gives no uniform error bound in
the coefficients. The sign of the second product and the support
differ here. Our sieve needs separate windows, odd entries and
uniform control after coordinate divisions.

For growing \(h>0\), Gan and Oh \cite[pp.~326--327, following (1.5)]{GO}
consider integral \(2\times2\) matrices of determinant \(h\) in a
fixed norm ball after division by \(\sqrt h\).
For the full signed box \([-N,N]^4\) with \(N=\lfloor\sqrt h\rfloor\),
Dhanda, Haynes and Prasala \cite[Theorem~2]{DHP} obtain an error
\(O(N\log N)\) for \(h=p\) and \(h=p^2\) with \(p\) prime.
Chapman and Mudgal \cite[Theorem~1.3 and Corollary~1.4]{CM} answer
their question about higher prime powers with an error
\(O_\nu(N^{1+\nu})\) throughout the wider range \(h=N^2+O(N)\).
This includes \(h=X\)
and \(N=\lfloor\sqrt X\rfloor\), since \(0\le X-N^2\le2N\).

At fixed \(h\ne0\), Guria \cite[Theorem~1.2]{Guria} allows one prime
and a weight on another entry. The matrix in \cite[Theorem~1.3,
\(q=1\)]{Guria} has two primes in one column. Pouly
\cite[Corollary~1.4]{Pouly} gives an asymptotic for
\(p_1p_2-p_3r=h\) in \([1,Y]^4\) with three primes and \(r\)
unrestricted in the box.
For every sufficiently large even \(X\), Rakhmonov
\cite[Theorem~2]{Rakh} obtains \(\gg X/(\log X)^3\) pairs of primes
\(p_1\asymp X^{0.452}\) and \(p_2\asymp X^{0.548}\) such that
\(m=X-p_1p_2\) satisfies \(\Omega(m)\le2\). This allows \(m\) to be
prime and does not prescribe the sizes of two factors of \(m\).

\subsection{Specialization of Grimmelt and Merikoski}

For almost every spectral parameter, interpret the continuous Hecke eigenvalues in
\cite[(3.7)]{GM} and \cite[(2.24)]{GMkernel} in the basis used in
Lemma~\ref{lem:norm}. At each cusp denominator, Young's character
sums \cite[(7.2) and proof of Theorem~8.1]{Young}, divided by the square root
of the block size, give a unitary change of basis by the orthogonality
identity following \cite[(8.2)]{Young}. It is the same for
all rotation types since right translations commute with this change.
Thus the spectral pairings and sums of squares are unchanged. The
cusp at infinity forms a singleton block, so its incoming constant
term in \cite[\S7.3.3]{GM} is unchanged as well.

We first specialize the automorphic determinant sum of Grimmelt
and Merikoski (GM)
\cite[Theorem~10.1 and Remark~4]{GM}. We detail the match for the
positive boxes used here. In particular, the two width factors in
\eqref{eq:widths} already follow from that result up to an arbitrarily
small power loss.

Start without the parity condition. In the notation of GM, use
\(q_1=1,\ q_2=D\), the trivial character, and the trivial determinant
twist. The weight is the indicator of \(s\mid M_{21},\ r\mid M_{22}\).
Left multiplication by an integral matrix of determinant prime to \(D\)
and lower left divisible by \(D\) multiplies the bottom row by a unit
modulo \(D\). Thus this weight satisfies their Definition~3.
On determinant one it selects the single coset
\(\Gd\gamma_0^{-1}\) by the argument of Section~\ref{sec:width}.
In the notation of GM, (2.13)--(2.15) use \(dg/\pi\) and
\(\cV_D/\pi\). Their ratio gives precisely our normalized integral.

Take point masses at the two GM indices \(h=X,\ k_{\rm GM}=1\),
with \(H=X,\ K=1\). The two column primitivity conditions are then
vacuous and \((h,k_{\rm GM}D)=1\) since \(D\) is odd.
Their three entry scales can be taken, up to
fixed factors, as
\[
 A_{\rm GM}=U,\qquad C_{\rm GM}=X/V,\qquad D_{\rm GM}=X/U.
\]
Thus \(A_{\rm GM}D_{\rm GM}=HK\). A fixed smooth window is covered
by finitely many dyadic patches. In these coordinates the remaining
entry is determined smoothly by the determinant since the lower left
entry is bounded away from zero on its own scale. After a fixed
rescaling of the weights, the patches satisfy GM Definition~2 with
seven derivatives and fixed smoothness parameter. The power margin
in the GM range condition absorbs fixed scale factors for large \(X\).
Since their \(Z\ll_F X\), we may take their \(\eta\) small enough
that \(Z^{O(\eta)}\ll_{F,\nu}X^\nu\) for any prescribed \(\nu>0\).

In GM (10.2) their overlap \(w(\sigma,I,I)\) is the indicator of
\(\gamma_0\Gd\gamma_0^{-1}\). The diagonal entries of \(\sigma\)
are bounded, the lower left is \(O(U/V)\), and the upper right is
\(O(V/U)\) and divisible by \(r\). Their parameter \(K_+\) can
therefore be taken \(\ll 1+V/(Ur)\). The term \(R_{0,\rm GM}\)
is bounded since \(UV\le X\). In their first alternative we have
\[
 \frac{C_{\rm GM}D_{\rm GM}}{HKq_2}
     =\frac{C_{\rm GM}}{A_{\rm GM}q_2}=R .
\]
Writing \(\sigma_\infty\) for their real spectral exponent and
\(\vartheta_D\) for the finite one, this alternative costs at most
\[
  X^{\vartheta_D}(1+R^{\sigma_\infty})
      (1+R^{1/2-\sigma_\infty})
       \ll X^{\vartheta_D}(1+R)^{1/2}.
\]
Thus at \(\vartheta_D=7/64\) the GM error is
\[
 \ll_{F,\nu} X^{1/2+7/64+\nu}
        (1+R)^{1/2}\big(1+V/(Ur)\big)^{1/2}
 \qquad(\nu>0).
\]
The diagonal restorations in \eqref{eq:corner} and \eqref{eq:allodd}
preserve the two coordinate congruences and change the normalized
lengths by bounded factors. At a remaining determinant \(n\) the
three entry scales shrink by \(\sqrt{n/X}\) up to these factors.
The two ratios above stay bounded by constant multiples of the
original ones. When \(n\) is bounded, a nonempty positive box
requires \(U\sqrt{n/X}\gg_F1\). Then \(U,V\asymp_F\sqrt X\)
and all entries are bounded. Hence the same geometric summation
works for the comparison. For any \(\kappa>0\), take \(\nu<\kappa/2\)
in the GM error when \(R\le X^{\kappa/2}\). Together with the Poisson
argument of Section~\ref{sec:poisson} for larger \(R\), this gives
\eqref{eq:asymp} at \(\theta=7/64\), hence also \eqref{eq:remainder}.

\paragraph{The later kernel estimate.}
For fixed \(f\), \cite[Theorem~7.1]{GMkernel} gives \eqref{eq:all}
with the stated factor \(1+j\). By compactness and a partition of
unity, write \(f(g)\) as a finite sum of terms \(F_0(u_0^{-1}g)\)
with fixed \(u_0\in G\) and \(F_0\) supported in the chart where
the entries \(a,c,d\) of \(g\) lie in \((1,2)\). Indeed, the left
translates of this open set cover \(G\). Here \(b=(ad-1)/c\),
so after division by a fixed constant each patch meets their
Definition~2 with all scales one and \(J=10\).

Use \(\Gd\) with trivial character, point masses at
\(B_1u_0,\gamma_0^{-1}B_2\), and Hecke coefficients supported with
value one at \(1,n\), respectively, where \(n=2^j\). By
\cite[(2.22)]{GMkernel} and \eqref{eq:period}, their discrepancy
multiplied by \(\sqrt n\) is this patch's contribution to
\(\mathcal A_j(f)\) minus its main term. Take \(X_0=2\),
\(X_1=X_2=1\) in their theorem. The Hecke factor is at most
\((1+j)n^\theta\) by Lemma~\ref{lem:norm}. Both diagonal kernels
are bounded and supported in a fixed compact set before periodization.
The multiplicity estimates of Section~\ref{sec:width} bound their
diagonal discrepancies by \(O_f(1+\xi^{-2}/D)\) and
\(O_f(1+\psi^{-2}/r)\), respectively, since conjugation by \(u_0\)
only changes the compact set. The geometric mean gives \(O_f(W)\).
This recovers \eqref{eq:all} for a fixed smooth test. Our direct
argument gives uniformity with only two derivatives.

In fact, after sorting, \(R=\max(U,C)\max(V,E)/X\) cannot increase
when divisors are removed. In the balanced box and in
Section~\ref{sec:prescribed}, \(R\) is bounded from the outset.
For these examples the spectral estimate, parity argument and sieve
therefore suffice. The Poisson estimate extends the argument to
windows with large \(R\).

\subsection{Comparison of the sieve remainders}\label{sec:prior}

Nevo and Sarnak \cite[Theorems~1.1 and 1.2]{NS} sieve integral
matrices of fixed determinant ordered by height. Gorodnik and Kadyrov
\cite[Theorems~1.2 and 1.4]{GK} sieve polynomial values in \(\Z[1/n]\)
on rational points of exact denominator \(n\) in shrinking real balls.
For \(A/n\in\SL(\mathbb Q)\), \(\det A=n^2\). Thus \(n=2^j\) gives
\(X=2^{2j}\) and requires at least one odd entry of \(A\). Here all four are odd.

Their sieve level is \(T_n(x)^\tau\), where \(T_n(x)\) counts points
in the ball. Write \(\iota=\iota(\SL)\) for the integer determined
by their spectral integrability exponent \cite[\S2]{GK}.
Write the radius in their (6.3) as the volume of the finite part of
the ball raised to the power \(-b/3\). For \(\dim\SL=3\), their
(6.3) and (6.15) give
\(\tau<\tau_0=((4\iota)^{-1}-b)/(16(1-b))\le1/64\).
Since \(\SL\) splits
over \(\mathbb Q_2\), their Theorem~6.2 applies to \(P=\{2\}\).
Repeating the calculation with their Theorem~3.1 in place of 3.2 gives
\[
 \tau<\tau_{0,P}=\frac{(2\iota)^{-1}-b}{16(1-b)}
        \le\frac1{32},\qquad 0<b<(2\iota)^{-1}.
\]
Both ceilings use \(\iota\ge1\) and concern powers of \(T_n(x)\).
Neither endpoint is claimed.

For four squares, the grouping of four coordinate divisors by their
least common multiple \(d\) and the factor \(4^{\omega(d)}\) occur
in a signed sum in Waibel \cite[Lemma~18]{Waibel}. For the same
quadratic form, Sun \cite[Theorem~1.1]{Sun} obtains a squarefree
product with two prime and two almost-prime variables for sufficiently
large integers congruent to \(4\) modulo \(24\).
Schindler and Sofos \cite[Lemma~4.1]{SS} give a smooth estimate
with separate coordinate divisibilities for complete intersections
under a Birch rank hypothesis. For a single quadratic form their
lemma requires rank strictly greater than four.

\begin{remark}[Normalization at \(2\)]
The numerical conclusions with \(\theta=0\) assume the local
hypothesis of Lemma~\ref{lem:norm}. In the sum in
\texttt{GT.Ramanujan} \cite{gln} over \(\mathbb Q\) at \(2\),
choose uniformizer \(2\). Right \(\mathrm{GL}_2(\Z_2)\)-invariance
allows the representatives \(\smat{2}{b}{0}{1}\), \(b=0,1\),
and \(\diag(1,2)\). For the usual adelization at odd level, inversion moves
them to the real component, giving \(\smat{1}{-b}{0}{2}\) and
\(\diag(2,1)\) up to scalars. Thus the bound \(2\sqrt2\) in that
normalization would apply to \(H_2\). This identifies the representatives
only. We do not deduce the classical hypothesis from the formal development.
\end{remark}

The sieve gives no lower bound for four prime variables. A general
even target would require separate local factors at its odd prime divisors.
For the dyadic target, neither term in \eqref{eq:asymp} increases under
the divisions in Proposition~\ref{prop:level}. This gives \eqref{eq:pointwise}
uniformly in \(r,s\) and the four windows with \(rUC=sVE=X\).
We use this estimate to derive the positive sieve and squarefree counts.

\begingroup
\small
\renewcommand{\refname}{References}
\phantomsection
\pdfbookmark[1]{References}{refs}

\endgroup
\end{document}